\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.09in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{xcolor,fancyhdr}
\definecolor{ink}{HTML}{143856}
\definecolor{accent}{HTML}{006C69}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=accent,urlcolor=accent,
pdfauthor={Kezhuo Yang and Xiaobin Ma},pdftitle={Optimal adaptive sampling for a recommendation list}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\E}{\mathbb E}

\newcommand{\PP}{\mathbb P}
\newcommand{\eps}{\varepsilon}
\newcommand{\ind}{\mathbf 1}

\begin{document}
\begin{center}
{\Large\bfseries\color{ink}Optimal adaptive sampling for a recommendation list\par}
\vspace{9pt}
\begin{tabular}{@{}c@{\hspace{1.4em}}c@{}}
\href{https://orcid.org/0009-0008-8261-0596}{\textbf{Kezhuo Yang}} &
\href{https://orcid.org/0009-0009-4551-1916}{\textbf{Xiaobin Ma}}\\[2pt]
{\small Shanghai Jiao Tong University} &
{\small South China University of Technology}
\end{tabular}\\[6pt]
{\small Preprint \quad $\cdot$ \quad 27 December 2026}
\end{center}

\begin{abstract}
A pool of $K$ items has an unknown relevant subset. Each query
reveals one membership bit with an independent symmetric error.
After $T$ queries the learner recommends $r$ items. Under an
exchangeable prior a single rule simultaneously maximizes every
upper tail of the hit count at every finite budget. Query either
rank $r$ or rank $r+1$ by signed feedback count, and recommend the
top $r$. The rule is also minimax after random relabeling.
For a fixed number $m$ of relevant items we determine the exact
optimal error exponent for every nontrivial hit threshold. The
formula has three regimes. It includes the known three-message
feedback exponent and gives a strict gain over every
nonadaptive design for exact support
recovery whenever $K>2$. We also derive an optimal policy and
exponent for Brownian observations at a deterministic deadline,
allowing heterogeneous prior weights for the policy theorem.
\end{abstract}

\section{Model and statements}

Let $S\subset[K]=\{1,\ldots,K\}$ be the relevant set.
A query to $i$ gives $+1$ with probability $q=1-p$ if $i\in S$
and with probability $p$ otherwise, where $0<p<1/2$. The other
outcome is $-1$. There is fresh independent noise at each query.
The learner adaptively chooses $T$ queries, with repetitions
allowed, and returns a set $A$ of size $1\le r<K$. Its hit count
is $|S\cap A|$. Scores start at zero and the queried score is
incremented by the signed outcome. Rank one has the largest score.

This is a binary relevance model. Sampling an item amounts to
requesting another noisy assessment of that item. It is also a
controlled multiple hypothesis test, with hypotheses indexed by
subsets. It permits randomization in all decisions. The noise rate
is common to all items and independent of the history.

\begin{theorem}[Finite-budget optimality]\label{finite}
Suppose $\Pr(S)=c_{|S|}$, with arbitrary nonnegative coefficients
normalized to give a probability distribution. At each step query
an item of current rank $r$ or $r+1$, choosing freely between
the two ranks and among ties. Return a highest-scoring set of
size $r$. This rule maximizes
\[
             \E\, U_{|S|}(|S\cap A|)
\]
for every family of nondecreasing real functions $U_m$ and every
$T\ge0$. With a uniform random permutation of labels applied to
a fixed such rule, it is also minimax separately for every support
size $m$. Neither $m$ nor $p$ is needed to run it.
\end{theorem}

Thus, for example, the same policy maximizes expected hits,
the chance of at least one hit, and the chance of returning only
relevant items. It does so simultaneously, without selecting a
utility in advance. The proof uses the one-step size of a score
change and commutation of operators for different items.

Let $P_T$ be the smallest possible worst-case probability of
fewer than $\ell$ hits over sets of size $m$. Assume
\[
 1\le m<K,\qquad \max(0,m+r-K)<\ell\le\min(m,r)
\]
to exclude deterministic answers. Write $\rho=q/p$ and use
natural logarithms. Define
\begin{equation}\label{chern}
 c(s)=-\log\big(p\rho^s+q\rho^{-s}\big),\qquad 0\le s\le1 .
\end{equation}
This strictly concave function satisfies $c(s)=c(1-s)$.

\begin{theorem}[Reliability of a list]\label{exp}
With $K,m,r,\ell,p$ fixed,
\begin{equation}\label{formula}
 \lim_{T\to\infty}-T^{-1}\log P_T=c(\lambda),\qquad
 \lambda=\max\left\{\frac12,\frac{\ell}{r+1},
                       1-\frac{m-\ell+1}{K-r+1}\right\}.
\end{equation}
For exact support recovery, $r=m=\ell$, the answer is
$c(1/(\max(m,K-m)+1))$. For a single relevant item and a list
of size $r$ it is $c(1/(K-r+1))$.
\end{theorem}

\paragraph{Relation to controlled sensing.}
The example of \cite[Section~V]{NAV} has $K=3$ and $m=r=\ell=1$,
up to the names of the two outcomes. Its open-loop exponent is
$2c(1/2)/3$. Equation (26) of that paper achieves $c(1/3)$
adaptively, with upper bound $c(1/2)$. Theorem~\ref{exp} gives
$c(1/3)$ as the optimum. This special case is already known
in feedback coding. For a single target a query isolates one
message on a binary symmetric channel with feedback. For three
messages every nonconstant binary partition is of this form up
to swapping the outputs. Mergen \cite{GM} studies this
correspondence and the single-target endpoints $r=1,K-1$,
including arbitrary prior weights, a Bellman exchange and sharp
prefactors for singleton decoding. Our focus is the full range
of list sizes, multiple relevant items, and the dependence on
the required overlap. For general active simple tests see the
differential-game formulation of \cite{V} and the PDE bounds of
\cite{VM}. Our finite-horizon comparison and the proof of
\eqref{formula} use only the special response structure above.

\section{A commuting-operator argument}

Use a reference law under which every query has positive outcome
with probability $p$. At a score vector $x\in\mathbb Z^K$ the
likelihood of a path under $S$ relative to this reference is
$\rho^{\sum_{i\in S}x_i}$. This remains true under adaptive choices
because the action kernels cancel. For a terminal list $A$ set
\[
 f_A(x)=\sum_{S\subset[K]} c_{|S|}
    \rho^{\sum_{i\in S}x_i} U_{|S|}(|S\cap A|),\qquad
 f(x)=\max_{|A|=r} f_A(x).
\]
If $j\in A$, $i\notin A$ and $x_i\ge x_j$, exchanging $j$ for
$i$ cannot decrease $f_A$. Pair sets differing by that same
exchange. For a fixed remainder the utility difference is
nonnegative and multiplied by a nonnegative factor proportional
to $\rho^{x_i}-\rho^{x_j}$. Thus any top $r$ is optimal.

For a function $v$ on the score lattice define
\[
 L_i v(x)=p v(x+e_i)+q v(x-e_i),\qquad
 v_0=f,\qquad v_{n+1}(x)=\max_i L_i v_n(x).
\]
The optimum Bayes utility is $v_T(0)$. All the $v_n$ are
permutation invariant. Each $f_A$ is harmonic under every $L_i$
because $p\rho+q/\rho=1$. The operators are positive and commute.

\begin{proof}[Proof of Theorem~\ref{finite}]
For one step, $L_i f\ge f$ for every $i$. If the scores at ranks
$r,r+1$ differ, an optimal list before the query is still optimal
after either outcome for every action. The scores are integral,
so a single step can at most create a tie across the boundary.
Then $L_i f=f$ for all actions. If the boundary is tied, the
same conclusion holds for actions outside that tied class, and
all actions inside it have equal value by symmetry. Thus both
ranks are optimal in either case.

Fix $s\in\{r,r+1\}$ and assume querying rank $s$ is optimal with
$n\ge1$ steps left at every lattice state. At the current state
choose $j$ at rank $s$. For any $i$ with $x_i\ne x_j$, changing
$x_i$ by one in either direction leaves $j$ eligible for rank $s$,
with ties ordered suitably. Therefore
\[
 L_i v_n(x)=L_i L_j v_{n-1}(x)
           =L_j L_i v_{n-1}(x)\le L_j v_n(x).
\]
For $x_i=x_j$ use symmetry. Induction proves both choices are
optimal, allowing arbitrary switches between them. The minimax
claim follows by taking the uniform law on size-$m$ subsets,
then symmetrizing to equalize utility on that orbit.
\end{proof}

\begin{corollary}[Single target with prior weights]\label{prior}
For $m=1$ the result holds for arbitrary positive prior masses
$\pi_i$ when the scores start at $\log_\rho\pi_i$.
\end{corollary}
\begin{proof}
Write $\pi_i=\rho^{b_i}z_i$ with $b_i$ integral and
$1\le z_i<\rho$. Fix the ordering of the $z_i$. Every policy
tree has expected reward linear in the prior masses, allowing
unnormalized masses. For any fixed sequence of outcomes and
actions the score order throughout the region of strict
ordering is determined by the integer parts and the fixed order
of the fractional multipliers. Thus a particular boundary policy
tree on that region is still a valid boundary policy on its
closure, resolving any extra ties by its original choices.
The ordered polytope $1\le z_{(1)}\le\cdots\le z_{(K)}\le\rho$
has vertices with all coordinates in $\{1,\rho\}$.
At every vertex all initial scores are integral and the preceding
proof applies starting from that lattice vector. Comparison with
each competing tree extends by linearity to the entire polytope.
Original ties can also be handled by symmetry at each continuation
state, since the current unnormalized masses determine that state.
\end{proof}

\section{Geometry of the boundary rule}

The exponent calculation needs only the zero initial state.
Choose a fixed query rank $j$ throughout. Write the ordered scores
at time $t$ as $x_1(t)\ge\cdots\ge x_K(t)$. Let $A_t$ be the
average above rank $j$, $B_t$ the average below it, and $y_t=x_j(t)$.
An empty group's average is defined to be zero. The sum
$Z_t=\sum_i x_i(t)$ is the signed random walk of the query outcomes.
Under the reference law its increments are independent.

\begin{lemma}\label{geometry}
The upper group is nondecreasing in each ordered coordinate, the
lower group nonincreasing, and each group's range is at most one.
Also
\[
 Z_t=(j-1)A_t+y_t+(K-j)B_t.
\]
At a step increasing $A$, $y$ equals the previous minimum of
the upper group and stays there. At a step decreasing $B$ it
equals the previous maximum of the lower group and stays there.
\end{lemma}
\begin{proof}
An upward move exchanges places with the upper group only at a
tie with its minimum, in which case it raises one minimum by one.
A downward move similarly lowers one maximum of the lower group.
The assertions follow from the zero initial state by induction.
\end{proof}

For a path $Z$ let $V_b^+(Z)$ denote the largest total increase
$\sum_\nu (Z_{v_\nu}-Z_{u_\nu})$ on at most $b$ disjoint time
intervals with integer endpoints, allowing shared endpoints.

\begin{lemma}\label{segments}
For $j\ge2$ and $b=\lceil\sqrt T\rceil+2$,
\[
                 V_b^+(Z)\ge j A_T-O_K(\sqrt T).
\]
\end{lemma}
\begin{proof}
Let $H=\lceil\sqrt T\rceil$. Use successive first times at
which $A$ reaches a positive multiple of $H$, starting with
time zero. These crossings are exact since the increases have
size $1/(j-1)$. At a crossing $|y-A|\le1$ by
Lemma~\ref{geometry}. Consider two consecutive times $u,v$,
including the first interval from zero. If $B$ did not decrease,
$Z_v-Z_u\ge jH-2$. Otherwise let $w$ be the last step decreasing
$B$ in this interval. At $w$, $y_w\le0$. Consequently
\[
 Z_v-Z_w=(j-1)(A_v-A_w)+y_v-y_w\ge A_v-1 .
\]
This suffices whenever $A_v\ge jH$. Discard the first $j-1$
intervals and the last incomplete one. We lose at most
$O_K(H)$ from $j A_T$, plus at most two per retained interval.
There are at most $T/H$ intervals, as claimed.
\end{proof}

\section{Exact exponent}

Set $d=m-\ell+1$ and let $x_i=x_i(T)$ be terminal ordered
scores. Among failing supports the largest log likelihood in
units of $\log\rho$ is
\begin{equation}\label{F}
 F=\sum_{i=1}^{\ell-1}x_i+\sum_{i=r+1}^{r+d}x_i .
\end{equation}
Indeed, use the best $\ell-1$ selected items and the best $d$
outside. Ties in the terminal choice do not affect the formula.
For a fixed boundary rank rule, Theorem~\ref{finite} and averaging
the likelihoods under the reference law give
\begin{equation}\label{sandwich}
 \binom{K}{m}^{-1}\E_0 \rho^F\le P_T\le \E_0\rho^F.
\end{equation}
Here $\E_0$ denotes reference expectation. We can choose either
boundary rank in this comparison.

\subsection{An upper bound on the error probability}

Play rank $r$. Write $\beta=1-\lambda$. Abbreviate $A=A_T$
and $B=B_T$. The lower group is nonempty and $y_T\ge B$.
Using \eqref{F}, Lemma~\ref{geometry} and $A\ge0\ge B$ gives
\begin{align}
 F&\le (\ell-1)A+d B+O_K(1)\notag\\
  &\le \beta Z_T+(\lambda-\beta)r A+O_K(1).
 \label{budget}
\end{align}
For the second inequality the coefficients available on the right
are $\lambda(r+1)-1\ge\ell-1$ on $A$ and
$\beta(K-r+1)\le d$ on $B$, respectively. When $r=1$ the
upper group and the first term in \eqref{F} are empty.
By Lemma~\ref{segments} the last expression in \eqref{budget}
is at most
\[
  \max_{\mathcal I}
     \left\{\beta Z_T+(\lambda-\beta)
         \sum_{(u,v]\in\mathcal I}(Z_v-Z_u)\right\}
                 +O_K(\sqrt T),
\]
where the maximum is over collections of at most
$\lceil\sqrt T\rceil+2$ disjoint intervals. There are at most
$\exp(O(\sqrt T\log(T+1)))$ such collections. For any deterministic
collection the exponent inside braces weights each increment by
$\lambda$ or $\beta$. The moment in base $\rho$ is exactly
$\exp(-T c(\lambda))$ since $c(\beta)=c(\lambda)$.
Bounding the maximum by a sum after exponentiation proves
\begin{equation}\label{achieve}
       P_T\le\exp\{-T c(\lambda)+O_{K,p}(\sqrt T\log(T+1))\}.
\end{equation}
The small family of intervals is needed because the times when
the upper group moves are chosen by the data.

\subsection{Matching changes of measure}

Tilt the reference law of the independent signed increments by
$\rho^{s Z_T}\exp(Tc(s))$ and denote this probability law by
$\PP_s$. Under it the increments have positive mean for $s>1/2$,
zero mean for $s=1/2$, and negative mean below $1/2$.
The lower bound in \eqref{sandwich} becomes
\begin{equation}\label{tilt}
 P_T\ge \binom{K}{m}^{-1}\exp(-Tc(s))\,\E_s\rho^{F-s Z_T}.
\end{equation}

\begin{lemma}\label{tilted}
Under positive drift and play at fixed rank $j$, the first $j$
scores equal $Z_T/j+o_{\Pr}(T)$ and all others are $o_{\Pr}(T)$.
Under negative drift the last $K-j+1$ scores equal
$Z_T/(K-j+1)+o_{\Pr}(T)$ and the rest are $o_{\Pr}(T)$.
Under zero drift all scores are $o_{\Pr}(T)$.
\end{lemma}
\begin{proof}
With positive drift the largest drawdown
$D=\max_{u\le v\le T}(Z_u-Z_v)$ is $o_{\Pr}(T)$ by the uniform
law of large numbers for partial sums. Up to any time $v$, take
$u$ to be the last step increasing the upper group, or zero if
absent. Then $A$ stayed constant after $u$, $B$ could only
decrease, and $y_u\ge0$. Hence $y_v\ge y_u-D$.
If there is a lower group, its last decrease leaves its maximum
within one of the then middle score. Thus the whole lower group
is bounded below by $-D-2$. If the upper group is nonempty,
$y_u\ge A_v-1$, so $y_v\ge A_v-1-D$. The ordering and the
sum identity give the positive-drift assertion, including the
empty upper group. Reflecting signs and reversing ranks gives
the negative case. Under zero drift, the running score of each
fixed item is a martingale with second moment at most $T$,
which suffices for fixed $K$.
\end{proof}

If $\lambda=1/2$, use $s=1/2$ in \eqref{tilt}. If
$\lambda=\ell/(r+1)>1/2$, play rank $r+1$ and tilt with
$s=\lambda$. Of the first $r+1$ scores exactly $\ell$ enter
\eqref{F}. If $\lambda=1-d/(K-r+1)>1/2$, play rank $r$ and
tilt with $s=1-\lambda$. Exactly $d$ of the last $K-r+1$ scores
enter \eqref{F}. In all cases Lemma~\ref{tilted} gives
$F-sZ_T=o_{\Pr}(T)$ under the tilted law. Restricting to
$F-sZ_T\ge-\eps T$ and then taking $\eps\downarrow0$ proves the
converse to \eqref{achieve}. This proves Theorem~\ref{exp}.
The freedom to use either boundary rank for the same
finite-horizon optimum is essential to this proof.

\section{The gain from feedback}

\begin{proposition}\label{static}
For exact recovery of a size-$m$ set, $1\le m<K$, the optimal
nonadaptive worst-case error exponent is $2c(1/2)/K$.
The adaptive exponent is strictly larger for every $K\ge3$.
\end{proposition}
\begin{proof}
Balanced counts and the terminal score order attain the stated
nonadaptive exponent by a union bound over all positive-negative
pairs. The moment of the signed difference with tilt $1/2$
gives a factor $\exp(-c(1/2))$ per observation of either item.

For the converse condition on any sampling schedule generated
in advance. The two least sampled items have combined count
$h\le 2T/K$. Under a uniform prior on size-$m$ sets the probability
that exactly one of that pair is relevant is
$2m(K-m)/(K(K-1))$. Even if all other memberships are disclosed,
conditional on that event this is a fair binary test with $h$
independent noisy bits, after reversing the second item's signs.
Its error is at least a constant depending on $p$ times
$(h+1)^{-1}e^{-h c(1/2)}$, by the central binomial term at
$\lfloor h/2\rfloor$. This bound survives averaging over schedules.
Finally $1/(\max(m,K-m)+1)\ge1/K$. Strict concavity of $c$ on
$[0,1/2]$ gives $c(1/K)>2c(1/2)/K$ when $K>2$.
\end{proof}

\paragraph{Example.}
With $K=10$, $m=3$, $r=5$ the three nontrivial requirements
of at least one, two or three hits have optimal exponents
$c(1/2)$, $c(1/3)$ and $c(1/6)$, respectively. All are attained
by the same sampling procedure. A high score is valuable for
the final list. Sampling a current boundary item has the greatest
decision value in this model.

\section{A deterministic deadline in continuous time}\label{continuous}

The lattice argument also gives a continuous-time theorem.
We now permit a weighted prior
\[
       \Pr(S)\ \propto\ c_{|S|}\prod_{i\in S}w_i,\qquad w_i>0,
\]
with nonnegative $c_m$, not all zero. For instance this includes
independent memberships with arbitrary odds and their conditioning
on a fixed size. Observe one item $J_t$ at a time through
\[
             dY_t=\ind_{\{J_t\in S\}}dt+dW_t
\]
until a deterministic deadline $T$. A signal of size $\mu>0$
amounts to replacing $T$ by $\mu^2 T$ by Brownian scaling.
The log scores are
\[
 X_i(t)=\log w_i+\int_0^t\ind_{\{J_s=i\}}(dY_s-ds/2).
\]
Use the weak formulation in which under a reference measure $Y$
is Brownian in the policy filtration, $J$ is predictable, and
the likelihood under $S$ is
$\exp(\sum_{i\in S}(X_i(t)-X_i(0)))$ at each finite time.
On conditioning on $S$, the observation equation follows by
change of measure. In particular no side information about $S$
is available. A deterministic deadline differs from the stopping
criterion of the single-target search problem in \cite{ERZ}.
For one target and one recommendation, Doerks, Ekstr\"om and
Tolonen-Weckstr\"om \cite[Theorem~8.2 and Remark~8.3]{DET}
already obtain both optimal policies and give explicit values.
Our argument recovers their policy conclusion by a lattice limit
and extends it to random subsets, lists and all monotone hit
utilities.

\begin{theorem}[Observation at a boundary rank]\label{cont}
Fix $j=r$ or $j=r+1$. There exists a weak policy observing an
item of current log score rank $j$ almost everywhere, optimal at
every deterministic deadline for every utility in
Theorem~\ref{finite}. Recommend the $r$ highest final scores.
Its value is also the supremum over policies switching only
at deterministic grid times, as the mesh tends to zero.
\end{theorem}

For one target and one recommendation, either a current leader
or a current runner-up can be followed optimally, for arbitrary
positive prior weights. The theorem is an existence statement
with ties handled by the limit below.

\begin{proof}
Ignore the common prior normalizer throughout. The terminal
reference reward is $f$ from Section~2 with $\rho^{x_i}$
replaced by $\exp(x_i)$. The same exchange proof applies.
We establish a limit of discrete optimal controls and compare
it with every continuous control.

\paragraph{A lattice of experiments.}
Use time step $h^2$, log increments $\pm h$ and reference
positive probability $p_h=1/(1+e^h)$. Round each initial log
weight to a multiple of $h$. The proof of Theorem~\ref{finite}
works at every integer starting point, hence applies here in
units of $h$. Use a fixed rank $j$ forever and break ties by a
fixed index order. Write $X^h$ for the log scores, $A_i^h$
for elapsed observation time of item $i$, and
\[
 M_i^h=X_i^h-X_i^h(0)-b_h A_i^h,\qquad
 b_h=(2p_h-1)/h\longrightarrow-1/2.
\]
At mesh times these are martingales with predictable covariations
$\ind_{\{i=k\}}4p_h(1-p_h) A_i^h$ for labels $i,k$.

Interpolate linearly. On compact time intervals the joint paths
are tight. Indeed the clocks are 1-Lipschitz and the fourth
moment of a martingale increment over $d$ steps is at most
$C d^2 h^4$ by the bounded-increment martingale inequality.
Interpolation gives a bound $C'|t-s|^2$ even within one step,
by scaling the partial increment. Along a subsequence on all
compact intervals let $(X,A,M)$ be a continuous limit.
The martingale identities for $M_i^h$ and the products minus
their predictable covariations pass to the limit by the moment
bounds, testing against bounded continuous functions of earlier
path values and rounding times down. Thus
\[
 X_i=X_i(0)+M_i-A_i/2,\quad
 d\langle M_i,M_k\rangle=\ind_{\{i=k\}}dA_i,\quad
 \sum_i A_i(t)=t.
\]
Each $dA_i$ is supported on times when $X_i$ has rank $j$,
including ties. This follows by uniform convergence on compact
intervals in a Skorokhod representation, since strict exclusion
from that rank persists on a neighborhood.

\paragraph{No fractional observation at ties.}
By the occupation density formula for $X_i-X_k$,
\[
  \int_0^T \ind_{\{X_i=X_k\}}\,d(A_i+A_k)=0
               \qquad(i\ne k).
\]
Consequently an item tied with another receives no time on the
tie set. Since the rates sum to one, rank $j$ is unique almost
everywhere and its clock then runs at rate one. Select that rank
predictably, using the index order at ties. With $Y=\sum_i M_i$
we have a Brownian motion by its quadratic variation, and
$M_i=\int\ind_{\{J=i\}}dY$ by taking the quadratic variation of
the difference. This realizes an admissible policy.

\paragraph{Comparison with the full class.}
Terminal expected rewards converge along this subsequence at
every fixed deadline. Indeed for each $S$ the exponential of
its score sum has uniformly bounded second moment on bounded
horizons. Each discrete conditional second-moment multiplier is
either one or $p_he^{2h}+(1-p_h)e^{-2h}=1+O(h^2)$, and the
continuous bound follows by the exponential martingale formula.
These bounds also handle rounding of the deadline.

First restrict a competing policy to a fixed finite partition
of time, with one action per interval. Its optimal reference
value is computed backwards by taking the maximum over $i$ of
the expected continuation with an independent normal increment
of mean $-t/2$ and variance $t$ in coordinate $i$ on an interval
of length $t$. Extra history cannot improve this recursion
because the future Brownian increment is independent of it.
The analogous discrete block recursion with endpoints rounded
down to the mesh converges to this one. For each block the sum
of the log increments converges to that normal law by the
bounded triangular-array central limit theorem. Induct backwards
using locally uniform convergence of the continuation functions.
For detail, if starting vectors converge, couple the block sums
to converge almost surely, and use the second-moment bound
above for uniform integrability. Every continuation is bounded
in absolute value by a fixed constant times
$\sum_S\exp(\sum_{i\in S}x_i)$, a sum of harmonic functions.
This proves convergence along every convergent sequence of
starting vectors, hence locally uniformly, and a finite maximum
preserves it. The unrestricted discrete optimum dominates each
such block optimum. Its limiting policy therefore dominates every
fixed partition.

Finally approximate any vector of predictable action indicators
in $L^2(dt\,d\PP_0)$ by elementary predictable processes on
deterministic partitions. Project each step to a nearest unit
vector, increasing the error norm by at most a factor two.
The terminal scores converge in $L^2$ by the stochastic integral
isometry, and expected rewards converge by the same moment bound.
This proves optimality and the supremum assertion, since on
each partition the recursion is implementable from observations
alone. The limiting construction used neither deadline nor utility.
\end{proof}

\begin{corollary}[One target, one recommendation]\label{deadline}
For the uniform single-target prior with $r=1$ the optimal
probability of a correct answer at time $T$ equals
\[
  \frac1K \E\exp\left((1-1/K)
                \sup_{0\le s\le T}(W_s-s/2)\right)
\]
for a standard Brownian motion $W$. Both a leader policy and
a runner-up policy attain this value.
\end{corollary}
\begin{proof}
Use the rank-one limit starting at zero. All lower scores equal
$B_t$ by Lemma~\ref{geometry} in the limit. The continuous
nonincreasing process $KB_t$ starts at zero, is at most
$Z_t=Y_t-t/2$, and decreases only when the scores coincide,
i.e.\ $KB_t=Z_t$. Thus it equals $\min_{s\le t} Z_s$.
The largest score is $Z_T-(1-1/K)\min_{s\le T}Z_s$.
Under the reference measure the optimal probability is the
expected exponential of that score divided by $K$. Tilting by
$\exp(Z_T)$ makes $Z$ Brownian with drift $1/2$. Negate this
process to obtain the formula. The two policy choices follow
from Theorem~\ref{cont}.
\end{proof}

\subsection{Continuous-time reliability}

\begin{corollary}\label{contexp}
For fixed size $m$ and the nontrivial thresholds of
Theorem~\ref{exp}, the continuous-time optimal worst-case miss
probability $P_T^{\rm cont}$ satisfies
\[
  \lim_{T\to\infty}-T^{-1}\log P_T^{\rm cont}
                      =\lambda(1-\lambda)/2 .
\]
\end{corollary}
\begin{proof}
Use the uniform size-$m$ law and symmetrize as before. Start
the scores at zero. In the limit construction of
Theorem~\ref{cont}, Lemma~\ref{geometry} passes to continuous
paths, with both group ranges zero. The nondecreasing $A$
can increase only when $y=A$, and the nonincreasing $B$ can
decrease only when $y=B$. These support assertions follow by
uniform convergence on compact intervals from the one-step
bounds in that lemma. Here $A,B$ are the group averages, distinct
from the observation clocks $A_i$. Also $Z_t=Y_t-t/2$.
Equations \eqref{F} and \eqref{sandwich} apply in log units with
base $e$.

For the converse tilt by $\exp(sZ_T+Ts(1-s)/2)$. The drift of
$Z$ is now $s-1/2$. The proof of Lemma~\ref{tilted} carries over
using the last time in the support of $dA$ or $-dB$ and the
Brownian maximal inequality. At zero drift each labeled score
is a martingale with quadratic variation at most $T$.
The same three choices of $j,s$ in \eqref{tilt} give the upper
bound on the exponent.

For achievability take $j=r$. To justify the interval count
in continuous time, restrict first to paths on which
$\max_i |X_i(T)|\le 4T$ and the oscillation of $Z$ on every
unit time interval with integer left endpoint up to $T$ is
at most $T^{2/3}$, truncating at $T$. Under each true support
the complement has probability $O_K(e^{-T})$ for large $T$.
Indeed each score has drift bounded by $1/2$ in absolute value
and martingale quadratic variation at most $T$. For $Z$ use
the Brownian maximum bound on each unit interval with the same
drift bound. Thus the complement contributes negligibly to the
actual miss probability.

If $r\ge2$, repeat the crossing argument of Lemma~\ref{segments}
with $H=T^{4/5}$. There are at most $4T/H$ intervals and the
loss is $O_K(H)$. Round all endpoints down to integers, preserving
disjointness and losing at most $8(T/H)T^{2/3}=o(T)$.
For $r=1$ no intervals are needed. Equation \eqref{budget}
now bounds $F$ on the restricted paths by a maximum of
$\exp(o(T))$ linear forms in Brownian increments, plus $o(T)$.
Each deterministic form weights increments by $\lambda$ or
$1-\lambda$, so its exponential has expectation
$\exp(-T\lambda(1-\lambda)/2)$. Sum these expectations, dropping
the path restriction after the pointwise bound, to conclude.
\end{proof}

\paragraph{Scope.}
The discrete theorem uses a common symmetric channel and fresh
noise. Its extension to arbitrary initial weights in
Corollary~\ref{prior} concerns a single target. The continuous
result allows product weights with a size factor because the
lattice spacing can be taken to zero. Both exponent statements
hold for fixed pool size. Neither optimizes over data-dependent
deadlines.

\par\medskip
\noindent\textbf{Use of AI.}
OpenAI Codex was used extensively for literature searches,
mathematical exploration, argument development and writing.
AI generated substantial parts of the mathematics and text
under human direction. Parts of this work have been checked
and understood by a human. This preprint has not undergone
independent peer review or formal verification.

\end{document}